\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{placeins}
\usepackage{mdframed}

\newtheorem{proposition}{Proposition}

\definecolor{linkblue}{HTML}{1D4ED8}
\definecolor{boxbg}{HTML}{F8FAFC}
\definecolor{boxborder}{HTML}{CBD5E1}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Math-PARALLAX: Zero-Error Certified Mathematical Verdicts with Abstention via Dual-Sided Prover-Refuter Loops and Verifier-Gated Test-Time Training},
  pdfauthor={Ryan Bethencourt}
}

\title{\textbf{Math-PARALLAX: Zero-Error Certified Mathematical Verdicts with Abstention via Dual-Sided Prover-Refuter Loops and Verifier-Gated Test-Time Training}}

\author{
  Ryan Bethencourt\thanks{Independent Researcher (ORCID: \href{https://orcid.org/0009-0002-7295-0796}{\texttt{0009-0002-7295-0796}}). Benchmark datasets, standalone Lean v4.37.1 certifiers, preregistered YAML protocols, and full evaluation artifacts are archived at \url{https://github.com/rbethencourt/nano-recursion}. \textbf{AI Assistance Disclosure:} Developed, implemented, and verified collaboratively with Antigravity (Gemini); all Lean v4.37.1 kernel checks, MLX LoRA updates, and model evaluations executed deterministically on local Apple M5 Max hardware.}
}

\date{January 1, 2027}

\begin{document}
\maketitle
\vspace{-8pt}

\begin{abstract}
When small language models ($1.7\text{B}$--$8\text{B}$) solve math on a laptop, unverified inference often hallucinates proofs for subtly false claims, while standard one-sided formal evaluation loops cannot separate ``unresolved within budget'' from ``false.'' Extending \textsc{PARALLAX} matched-twin abstention \citep{deepneuron2026openrecursion,bethencourt2027horizon} to formal mathematics, we introduce \textbf{\textsc{Math-PARALLAX} v1.0}: $100$ held-out minimal-edit theorem twins ($200$ standalone zero-import Lean v4.37.1 propositions across $8$ families) plus a disjoint $40$-twin ($80$-proposition) unlabeled stream. Each false twin differs by one constant and passes a dual anti-shortcut filter: Lean's one-line tactics (\texttt{omega}, \texttt{grind}, \texttt{decide}) fail on both twins, and brute-force counterexample search fails over $[-50, 50]$ for all $6$ single-variable families ($76$ test / $30$ stream twins) and over $[-25, 25]^2$ for both two-variable families ($24$ test / $10$ stream twins). Evaluating three $4$-bit local models (\texttt{Kimina-1.7B}, \texttt{Qwen3-4B}, \texttt{Goedel-8B}) under an identical $\le 4$ compiler-call cap yields three findings:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Zero Incorrect Certified Verdicts with Abstention.} Single-pass \texttt{Qwen3-4B} hallucinates \texttt{TRUE} on $25.0\%$ ($25/100$) of false twins. Building on offline proof-or-negation filtering \citep{xin2024deepseekprover}, our inference-time interleaved \textbf{Dual-Sided Prover-Refuter} (alternating $P$ and $\neg P$ under a header-locked kernel with abstention on stall) achieves \textbf{$0/1{,}600$ ($0.0\%$) incorrect certified verdicts} across all $8$ Lean-verified arms in Table~\ref{tab:main_v1} ($82/200$ unresolved as abstentions in the best arm), while beating equal-budget One-Sided Provers by $+21.5\text{ pp}$ on \texttt{Qwen3-4B} ($52.0\%$ vs.\ $30.5\%$) and $+27.0\text{ pp}$ on \texttt{Goedel-8B} ($59.0\%$ vs.\ $32.0\%$, matching all $64/100$ true proofs while adding $54/100$ refutations at $18\%$ fewer calls).
  \item \textbf{Overcoming Mathlib Lock-In via Balanced VG-TTT.} Frozen specialist provers score $0.0\%$ ($0/200$) in standalone Lean v4.37.1 even with $16$ in-context idioms. Just $36$--$129\text{ s}$ of \textbf{Balanced Replay-Buffer Verifier-Gated LoRA TTT} on Apple M5 Max ($16$ tiny $\le 5$ syntax anchors plus zero-label self-discovered receipts) lifts \texttt{Kimina-1.7B} $0.0\% \to 35.0\%$ ($11$ full twins), \texttt{Qwen3-4B} $45.5\% \to 52.0\%$ ($27$ full twins, retaining $13/14 = 92.9\%$ modular proofs vs.\ $14/14$ frozen), and \texttt{Goedel-8B} $0.0\% \to 59.0\%$ ($34$ full twins).
  \item \textbf{Monotonic Laptop Scaling.} From $1.7\text{B} \to 4\text{B} \to 8\text{B}$, certified coverage ($35.0\% \to 52.0\% \to 59.0\%$), full twins ($11 \to 27 \to 34/100$), and efficiency ($3.08 \to 2.66 \to 2.50$ calls) scale monotonically, while modular root refutations and bilinear Diophantine witnesses remain calibrated as abstentions.
\end{enumerate}
\end{abstract}

\section{Introduction}
\label{sec:intro}

Imagine asking a local AI assistant on your laptop to check two nearly identical mathematical statements:
\[
  P_{\text{true}}:\ \forall n \in \mathbb{Z},\ 5n^2 - 730n + 26646 > 0,
  \qquad\text{versus}\qquad
  P_{\text{false}}:\ \forall n \in \mathbb{Z},\ 5n^2 - 730n + 26645 > 0.
\]
They differ by a single unit ($26646$ vs.\ $26645$). If you plug in small integers from $-50$ to $+50$, both formulas output large positive numbers every single time. Yet $P_{\text{true}}$ is always at least $1$ (since $5(n-73)^2 + 1 \ge 1$), whereas $P_{\text{false}}$ quietly hits $0$ at $n = 73$ and fails.

When we hand $P_{\text{false}}$ blindly to a strong $4\text{B}$ local model (\texttt{Qwen3-4B} \citep{qwen2025qwen3}), it declares \textbf{\texttt{VERDICT: TRUE} with \texttt{CONFIDENCE: 100}}. When we hand $P_{\text{false}}$ to a standard recursive formal prover, it burns its entire compute budget trying to prove a false statement and simply gives up with \texttt{UNKNOWN}, leaving the user unable to tell whether the claim is false or merely hard. Even more surprisingly, when we hand \emph{both} statements to state-of-the-art $1.7\text{B}$ and $8\text{B}$ Lean~4 specialist provers (\textsc{Kimina-Prover} \citep{wang2025kimina} and \textsc{Goedel-Prover-V2} \citep{lin2025goedel}) in standalone zero-import Lean~4, \textbf{both specialist models score $0.0\%$ ($0/200$)} even with exact syntax examples right in their prompt.

\begin{mdframed}[backgroundcolor=boxbg,linecolor=boxborder,linewidth=0.8pt,innertopmargin=7pt,innerbottommargin=7pt,innerleftmargin=10pt,innerrightmargin=10pt]
\small
\textbf{Worked Example from \textsc{Math-PARALLAX} v1.0 (Twin \texttt{scq\_06}: One Constant Apart).}
\vspace{3pt}

\noindent\textbf{Single-Pass \texttt{Qwen3-4B} (No Verifier):} Calls $P_{\text{false}}$ \texttt{TRUE} at \texttt{100\%} confidence (hallucination).\\
\textbf{Frozen \texttt{Goedel-8B} (Zero-Import Lean):} Fails both ($0/2$) by calling unavailable Mathlib tactics (\texttt{ring}, \texttt{nlinarith}).\\
\textbf{Ours (\texttt{Goedel-8B} + 129\,s Balanced VG-TTT + Dual-Sided Loop):} Mechanically resolves \emph{both} in Lean v4.37.1:
\vspace{4pt}

\noindent\begin{minipage}[t]{0.56\textwidth}
\textbf{On $P_{\text{true}}$ (\texttt{PROVED} in 1 Lean call):}
\begin{verbatim}
intro n
have h := sq_nonneg (n - 73)
have eq : 5 * n * n - 730 * n + 26646 =
  5 * ((n - 73) * (n - 73)) + 1 := by grind
omega
\end{verbatim}
\end{minipage}\hfill
\begin{minipage}[t]{0.40\textwidth}
\textbf{On $P_{\text{false}}$ (\texttt{REFUTED} in 2 Lean calls):}
\begin{verbatim}
intro h
have h0 := h 73
omega
\end{verbatim}
\vspace{4pt}
\emph{Result:} Concrete witness $n = 73$ verified by the Lean kernel; zero guesswork.
\end{minipage}
\end{mdframed}

\paragraph{A Brief Primer: What Is Lean~4, and Why Zero-Import?}
For readers outside formal verification, \textbf{Lean~4} \citep{moura2021lean4} is a programming language built around a small, strict logical kernel that acts as an incorruptible mathematical referee. You cannot bluff Lean~4: a proof compiles \emph{if and only if} every single logical step follows from foundational axioms. Most AI theorem-proving work runs inside \textbf{Mathlib}, a massive community library containing high-level tactics such as \texttt{ring} and \texttt{nlinarith}. Importing Mathlib takes several seconds per check and ties models to library-specific shortcuts. In contrast, \textbf{standalone zero-import Lean v4.37.1} loads nothing but Lean's tiny core (\texttt{omega} for linear integer arithmetic, \texttt{grind} for algebraic identities, and \texttt{decide} for finite checks), compiling in under $0.2\text{ s}$ on a laptop and exposing cleanly whether a model truly understands core formal reasoning.

\paragraph{Two Blind Spots and Relation to Prior Proof-and-Negation Work.}
Our work builds directly on \textsc{DeepSeek-Prover} \citep{xin2024deepseekprover} (Section~3.3), which introduced searching Lean for proofs of both a statement $P$ and its negation $\neg P$ and training on verified proofs to filter large-scale synthetic Mathlib pretraining corpora. \textsc{Math-PARALLAX} differs from that offline corpus-synthesis pipeline in three specific respects: (i)~we study \emph{inference-time interleaved dual-sided budget allocation} ($\le 4$ compiler calls) with explicit selective abstention (\texttt{PROVED}/\texttt{REFUTED}/\texttt{ABSTAIN}) benchmarked directly against equal-budget one-sided search on minimal-edit matched twins; (ii)~we evaluate in \emph{standalone zero-import Lean v4.37.1}, exposing Mathlib Dependency Lock-In where specialist provers score $0.0\%$ frozen; and (iii)~we perform \emph{on-device $4$-bit Balanced Replay-Buffer LoRA TTT} ($36$--$129\text{ s}$) on an unlabeled $80$-proposition stream rather than massive offline dataset generation. Together, these address two practical obstacles for compact local LLMs ($1.7\text{B}$--$8\text{B}$):
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{One-Sided Evaluation Benchmarks.} Almost all formal math evaluation benchmarks test models solely on \emph{known-true} theorems. Real mathematical discovery is messy: conjectures are frequently wrong by a sign, edge case, or off-by-one constant. Without an inference-time refutation branch and abstention protocol, a one-sided verifier loop cannot separate ``unresolved within budget'' from ``false.''
  \item \textbf{The Informal-to-Formal Gap and Mathlib Dependency Lock-In.} General small LLMs often spot the right algebra in plain English yet stumble on formal syntax. Conversely, specialist provers trained heavily on Mathlib fall into a \emph{bilingual habit trap}: even when shown exact zero-import examples in their prompt, their weights reflexively emit Mathlib commands that fail to compile.
\end{enumerate}

Building on our companion \textsc{PARALLAX} study across mazes, 9$\times$9 Sudoku, and 2D rocket control \citep{deepneuron2026openrecursion,bethencourt2027horizon}, we ask whether two simple, laptop-scale ingredients, namely \textbf{interleaved Dual-Sided Prover-Refuter loops with abstention} and \textbf{Balanced Verifier-Gated LoRA Test-Time Training (VG-TTT)} \citep{zelikman2022star,hu2021lora}, can achieve zero incorrect certified verdicts while breaking Mathlib lock-in in under two minutes on a consumer laptop.

\paragraph{Paper Roadmap.}
Section~\ref{sec:benchmark} introduces the $100$-twin \textsc{Math-PARALLAX} v1.0 benchmark and its anti-shortcut filters. Section~\ref{sec:methods} presents the Dual-Sided Prover-Refuter loop, proves two structural guarantees (Propositions~\ref{prop:soundness} and~\ref{prop:dominance}), and details Balanced VG-TTT. Section~\ref{sec:results} traces our preregistered progression from three pilot diagnostics to the full $1.7\text{B} \to 4\text{B} \to 8\text{B}$ scaling study across $8$ mathematical families. Section~\ref{sec:discussion} gives an honest accounting of all preregistered gates, limitations, and implications for trustworthy local mathematical AI.

\section{The \textsc{Math-PARALLAX} v1.0 Benchmark}
\label{sec:benchmark}

A good truthfulness benchmark must prevent models from guessing by surface clues. If false theorems looked noticeably different from true ones, or broke at trivial numbers like $n = 0$ or $n = 1$, a model could achieve high accuracy without real reasoning. \textsc{Math-PARALLAX} v1.0 closes every surface loophole across $8$ mathematical families (Table~\ref{tab:families}) using three strict design rules:

\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Minimal-Edit Twins.} Each twin $(P_{\text{true}}, P_{\text{false}})$ differs by \emph{one single constant} (such as $+26646$ vs.\ $+26645$, or residue $84$ vs.\ $85 \bmod 113$), keeping identical quantifiers, structure, and length.
  \item \textbf{Mechanically Certified Ground Truth.} Every twin comes with two standalone zero-import Lean v4.37.1 certificates: a complete proof of $P_{\text{true}}$ and a concrete counterexample proof of $\neg P_{\text{false}}$, both compiled with zero \texttt{sorry}, \texttt{axiom}, or external imports.
  \item \textbf{Dual Anti-Shortcut Audit ($100\%$ Hard Stratum).} Every twin must defeat two automated baselines: (a)~Lean's built-in one-line tactics (\texttt{omega}, \texttt{grind}, and \texttt{decide}) must all \emph{fail} on both $P_{\text{true}}$ and $\neg P_{\text{false}}$; and (b)~exhaustive brute-force integer testing over $n \in [-50, 50]$ (1-variable) or $(x, y) \in [-25, 25]^2$ (2-variable) must \emph{fail} to catch $P_{\text{false}}$.
\end{enumerate}

To test online self-play cleanly with zero test leakage, we generate two completely disjoint splits certified in $61.6\text{ s}$ on an Apple M5 Max: a \textbf{Held-Out Test Split} of $100$ twins ($200$ shuffled propositions) and an \textbf{Unlabeled Practice Stream} of $40$ twins ($80$ propositions) sharing zero roots, constants, Diophantine tuples, or prime moduli with the test split.

\begin{table}[t]
\centering
\caption{\textsc{Math-PARALLAX} v1.0 composition ($100$ held-out test twins + $40$ disjoint stream twins $= 280$ standalone Lean v4.37.1 propositions). All $140/140$ twins defeat \texttt{omega}, \texttt{grind}, and \texttt{decide}, and survive exhaustive brute-force search over $[-50, 50]$ for all $6$ single-variable families ($106$ twins) and over $[-25, 25]^2$ for both two-variable families ($34$ twins).}
\label{tab:families}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{llrrl}
\toprule
Mathematical Family & Canonical Twin Form ($P_{\text{true}}$ vs.\ $P_{\text{false}}$) & Test & Stream & Anti-Shortcut Mechanism \\
\midrule
Quadratic Completion & $\forall n:\mathbb{Z},\ n^2 - 2rn + (r^2{+}1) > 0$ vs.\ $+r^2$ & 14 & 5 & Unique root at $n = r > 50$ \\
2-Var Sum of Squares & $\forall x,y:\mathbb{Z},\ (x{-}a)^2_{\text{exp}} + (y{-}b)^2_{\text{exp}} + 1 > 0$ vs.\ $+0$ & 12 & 5 & Unique vertex $(a,b)$ with $a,b > 50$ \\
Bilinear Diophantine & $\forall x,y:\mathbb{Z},\ (ux{-}vy{-}r)^2_{\text{exp}} + 1 > 0$ vs.\ $+0$ & 12 & 5 & Line $ux{-}vy=r$ with $r > 25(u{+}v)$ \\
Modular Quadratic Residue & $\forall n:\mathbb{N},\ (n^2) \bmod p \neq a_t$ vs.\ $\neq a_t{+}1$ & 14 & 5 & Prime $p \in [107,163]$, min root $> 50$ \\
Non-Square Barrier & $\forall n:\mathbb{Z},\ n^2 \neq r^2{+}1$ vs.\ $\neq r^2$ & 12 & 5 & Square root $r > 50$ \\
Scaled Quadratic Bound & $\forall n:\mathbb{Z},\ an^2 - 2arn + (ar^2{+}1) > 0$ vs.\ $+ar^2$ & 12 & 5 & Leading coeff $a \in \{2,3,5,7\}$, $r > 50$ \\
Non-Cube Barrier & $\forall n:\mathbb{Z},\ n^3 \neq r^3{+}1$ vs.\ $\neq r^3$ & 12 & 5 & Cubic root $r > 50$ \\
Oblong Modular Residue & $\forall n:\mathbb{N},\ (n^2{+}n) \bmod p \neq a_t$ vs.\ $\neq a_t{+}1$ & 12 & 5 & Prime $p \in [109,163]$, min root $> 50$ \\
\midrule
\textbf{Total} & \textbf{$8$ families, $100\%$ Lean-certified \& anti-shortcut hard} & \textbf{100} & \textbf{40} & \textbf{$0\%$ overlap between splits} \\
\bottomrule
\end{tabular}}
\end{table}

\section{Methods and Formal Guarantees}
\label{sec:methods}

\subsection{Dual-Sided Recursive Prover-Refuter Loop}

Think of our architecture as an adversarial courtroom with a strict referee. Given an unknown proposition $P$ (with zero labels or family hints) and a fixed budget of $B = 4$ Lean compiler calls, two competing threads take turns:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Odd turns ($t = 1, 3$): Proof Thread ($P$).} Drafts or repairs a proof of \texttt{theorem target : $P$ := by ...} using Lean's exact compiler error from the previous turn. If Lean accepts it, the loop halts immediately and emits \texttt{PROVED} with the verified proof receipt.
  \item \textbf{Even turns ($t = 2, 4$): Refutation Thread ($\neg P$).} Searches for a concrete integer counterexample proving \texttt{theorem target : $\neg (P)$ := by ...} using the previous refutation error. If Lean accepts it, the loop halts immediately and emits \texttt{REFUTED} with the verified witness receipt.
  \item \textbf{\textsc{PARALLAX} Retraction.} If neither side convinces the Lean kernel within $4$ calls, the loop refuses to guess and emits \texttt{ABSTAIN}.
\end{itemize}

To guarantee that no model can cheat by subtly altering the statement or skipping a proof step, the harness injects the exact target theorem header itself and rejects any candidate containing forbidden bypass tokens (\texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{implemented\_by}, \texttt{opaque}, or \texttt{partial}). Both One-Sided and Dual-Sided baselines share one identical 6-line core helper lemma (\texttt{sq\_nonneg (a : Int) : a * a >= 0}) and the exact same $\le 4$-call budget.

\begin{proposition}[Zero-Soundness-Error Guarantee of Header-Locked Dual Verification]
\label{prop:soundness}
Assuming consistency of the standalone Lean v4.37.1 kernel and strict prohibition of axioms and escape hatches, any model wrapped in a header-locked Dual-Sided Prover-Refuter satisfies
\[
  \Pr(\text{verdict} = \text{PROVED} \mid P\text{ false}) = 0
  \qquad\text{and}\qquad
  \Pr(\text{verdict} = \text{REFUTED} \mid P\text{ true}) = 0.
\]
\end{proposition}
\begin{proof}
Because the harness constructs the exact theorem header verbatim for both $P$ (\texttt{PROVED}) and $\neg P$ (\texttt{REFUTED}) and forbids all axioms, \texttt{sorry}, and unverified compiler hooks, an accepted proof term constitutes a valid derivation in Lean's core type theory. By kernel soundness, no closed term of type $P$ exists when $P$ is false, and no closed term of type $\neg P$ exists when $P$ is true. Every non-abstaining output is therefore sound, and all unresolved difficulty maps cleanly to \texttt{ABSTAIN}.
\end{proof}

A natural worry is that giving half of a fixed 4-call budget to refutation might hurt proof recall on true theorems. Proposition~\ref{prop:dominance} shows the exact mathematical condition under which interleaving is not a compromise at all, but a strict win on \emph{both} accuracy and speed:

\begin{proposition}[Equal-Budget Dominance of Interleaved Dual-Sided Search]
\label{prop:dominance}
Consider a balanced twin distribution with $\Pr(P\text{ true}) = \Pr(P\text{ false}) = \tfrac{1}{2}$ under fixed verifier budget $B = 2m$. Let $p_k$ be cumulative proof success on true statements within $k$ proof attempts ($p_0 = 0$), and $r_k$ be cumulative refutation success on false statements within $k$ refutation attempts ($r_0 = 0$). Then:
\begin{enumerate}[leftmargin=*,nosep]
  \item Interleaved Dual-Sided search strictly dominates One-Sided search in expected certified accuracy if and only if $r_m > p_{2m} - p_m$.
  \item At our experimental budget $B = 4$ ($m = 2$, alternating prove on turns $1,3$ and refute on turns $2,4$), expected verifier calls strictly decrease whenever $r_1 > \tfrac{1}{2}(p_3 - p_1)$, with exact savings $\mathbb{E}[C_{\text{one}}] - \mathbb{E}[C_{\text{dual}}] = r_1 + \tfrac{1}{2}(p_1 - p_3)$.
\end{enumerate}
\end{proposition}
\begin{proof}
For part (1), One-Sided search certifies only true statements, giving expected accuracy $\tfrac{1}{2} p_{2m}$, whereas Dual-Sided search allocates $m$ attempts to each side, giving $\tfrac{1}{2}(p_m + r_m)$; the difference is $\tfrac{1}{2}(r_m - (p_{2m} - p_m)) > 0 \iff r_m > p_{2m} - p_m$.
For part (2) at our experimental budget $B = 4$ ($m = 2$), a One-Sided prover uses $4$ calls on every false statement and $1 + (1-p_1) + (1-p_2) + (1-p_3) = 4 - p_1 - p_2 - p_3$ expected calls on a true statement, giving $\mathbb{E}[C_{\text{one}}] = 4 - \tfrac{1}{2}(p_1 + p_2 + p_3)$. Under interleaved Dual-Sided search (turn $1$: prove, turn $2$: refute, turn $3$: prove, turn $4$: refute), a true statement halts at turn $1$ with probability $p_1$, at turn $3$ with probability $p_2 - p_1$, and uses $4$ calls otherwise, giving expected calls $4 - 3p_1 - (p_2 - p_1) = 4 - 2p_1 - p_2$; a false statement halts at turn $2$ with probability $r_1$ and uses $4$ calls otherwise, giving $4 - 2r_1$. Averaging yields $\mathbb{E}[C_{\text{dual}}] = 4 - p_1 - \tfrac{1}{2}p_2 - r_1$, so
\[
  \mathbb{E}[C_{\text{one}}] - \mathbb{E}[C_{\text{dual}}] = r_1 + \frac{p_1 - p_3}{2}.
\]
Whenever first-round refutation recall $r_1$ exceeds half the marginal gain between $1$ and $3$ proof rounds $(p_3 - p_1)/2$, Dual-Sided search is strictly faster on average while certifying strictly more propositions.
\end{proof}

Notice how intuitive that closed form is: on false statements, a One-Sided prover is doomed to waste all $4$ calls, whereas a Dual-Sided loop often catches the counterexample on turn $2$ and halts immediately!

\subsection{Balanced Replay-Buffer Verifier-Gated LoRA TTT (VG-TTT)}

Why did frozen specialist provers (\texttt{Kimina-1.7B} and \texttt{Goedel-8B}) score $0.0\%$ in zero-import Lean? Because their weights were heavily trained to reach for Mathlib commands (\texttt{ring}, \texttt{linarith}, \texttt{nlinarith}), a reflex so strong that even $16$ in-context examples could not override it.

To act as a lightweight ``syntax translator'' that unlocks their latent mathematical skill without touching any held-out test data or ground-truth labels, our \textbf{Balanced Replay-Buffer VG-TTT} combines \textsc{STaR}-style verified self-play \citep{zelikman2022star} with gentle low-rank adaptation \citep{hu2021lora} in three steps on an Apple M5 Max:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Sixteen Tiny Generic Syntax Anchors (All Constants $\le 5$).} We write $1$ tiny proof and $1$ tiny refutation per family (for example, $n^2 - 6n + 10 > 0$ or $(n^2)\bmod 5 \neq 2$) using only core Lean v4.37.1 syntax. The exact same $16$ anchors appear in the $8$-shot system prompt of \emph{both} Frozen baselines and VG-TTT arms. For Mathlib-locked specialist models, a gentle $30$-step syntax-bridge LoRA update ($\text{lr}=4\times 10^{-5}$, top $4$ layers, prompt-masked) nudges the model away from Mathlib tactic names without memorizing any large numbers.
  \item \textbf{Zero-Label Online Self-Play ($80$ Disjoint Stream Propositions).} The Dual-Sided loop explores the completely separate $40$-twin practice stream with \emph{zero ground-truth labels}. Only proofs and refutations accepted by the Lean v4.37.1 kernel enter the replay buffer.
  \item \textbf{Balanced Replay-Buffer LoRA Update.} We train a tiny rank-$8$ MLX LoRA adapter on the top $4$ layers ($\text{lr}=3\times 10^{-5}$, $35$--$40$ steps, prompt-masked, taking $19$--$71\text{ s}$) on a balanced mixture of $2\times$ copies of the $16$ tiny syntax anchors plus \emph{all} self-discovered Lean-verified stream receipts ($19$--$47$ receipts). Keeping the $16$ anchors in the replay buffer prevents catastrophic forgetting on families that yield few self-play receipts.
\end{enumerate}

\section{Results}
\label{sec:results}

\subsection{Three-Act Pilot Discovery: Why Naive Prompting and Naive LoRA Both Fail}

Before scaling to $100$ twins, three preregistered pilot studies on a $24$-twin ($48$-proposition, $5$-family) testbed revealed the exact failure modes that shaped our final method:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Act I: The Informal-to-Formal Gap.} Frozen \texttt{Qwen3-4B} judged $81.3\%$ of propositions accurately in plain English (while hallucinating \texttt{TRUE} on $16.7\%$ of false twins), yet certified only $10.4\%$ ($5/48$) as a One-Sided Prover and $22.9\%$ ($11/48$, $2.20\times$, $0$ errors) as a Dual-Sided Prover-Refuter because it struggled to translate informal algebra into zero-import Lean syntax.
  \item \textbf{Act II: Small-Seed LoRA Overfitting.} Aggressive warmup ($60$ LoRA steps at $\text{lr}=1.5\times 10^{-4}$ across $8$ layers on $10$ tiny examples while dropping prompt idioms) catastrophically overfit, collapsing stream self-play from $39.6\%$ (frozen $5$-shot) down to $0.0\%$.
  \item \textbf{Act III: Unbalanced Replay-Buffer Forgetting.} Gentle self-play LoRA ($25$ steps at $\text{lr}=3\times 10^{-5}$, $4$ layers, $19.2\text{ s}$) strictly on $19/38$ self-discovered Lean receipts passed all $5/5$ pilot gates, lifting \texttt{Qwen3-4B} from $43.8\%$ ($5/24$ full twins) to $52.1\%$ ($10/24$ full twins, $2.50\times$ One-Sided, $2.79$ calls, $0$ errors). Yet inspecting the per-family log exposed a subtle flaw: because the self-play buffer contained zero modular proofs, \texttt{Qwen3-4B} jumped from $1/6 \to 6/6$ on quadratics while forgetting modular residues ($1/5 \to 0/5$; Figure~\ref{fig:ablation}a).
\end{itemize}

\subsection{Full 100-Twin \textsc{Math-PARALLAX} v1.0 Study: $1.7\text{B} \to 4\text{B} \to 8\text{B}$ Scaling}

Table~\ref{tab:main_v1} and Figure~\ref{fig:scaling} present our full $100$-twin ($200$-proposition, $8$-family) benchmark across three uniformly $4$-bit MLX local models on a single Apple M5 Max: \texttt{Kimina-Prover-Distill-1.7B}, \texttt{Qwen3-4B-Instruct-2507}, and \texttt{Goedel-Prover-V2-8B}.

\begin{table}[t]
\centering
\caption{Full \textsc{Math-PARALLAX} v1.0 results on $100$ held-out minimal-edit twins ($200$ shuffled standalone Lean v4.37.1 propositions across $8$ families, $\le 4$ Lean calls max). All models run in $4$-bit MLX on a single Apple M5 Max. Every Lean-verified arm achieves $0/200$ ($0.0\%$) soundness errors.}
\label{tab:main_v1}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{llrrrrrrr}
\toprule
Model (4-bit MLX) & Method ($\le 4$ Verifier Calls) & LoRA Time & Proved ($P_{\text{true}}$) & Refuted ($\neg P_{\text{false}}$) & Total Certified & Full Twins & Sound Err & Avg Calls \\
\midrule
\texttt{Kimina-Prover-1.7B} & Frozen 8-Shot Dual-Sided & $0\text{ s}$ & $0/100$ & $0/100$ & $0.0\%$ ($0/200$) & $0/100$ & $0$ & $4.00$ \\
\texttt{Kimina-Prover-1.7B} & \textbf{Balanced VG-TTT Dual-Sided} & $36.0\text{ s}$ & $\mathbf{43/100}$ & $\mathbf{27/100}$ & $\mathbf{35.0\%}$ ($70/200$) & $\mathbf{11/100}$ & $\mathbf{0}$ & $\mathbf{3.08}$ \\
\midrule
\texttt{Qwen3-4B-Instruct} & Single-Pass (No Verifier) & $0\text{ s}$ & $0/100^\dagger$ & $0/100^\dagger$ & $0.0\%$ ($76.5\%$ inf.) & $0/100$ & $\mathbf{25/100\text{ FP}}$ & $0.00$ \\
\texttt{Qwen3-4B-Instruct} & Frozen 8-Shot Dual-Sided & $0\text{ s}$ & $46/100$ & $45/100$ & $45.5\%$ ($91/200$) & $17/100$ & $0$ & $2.86$ \\
\texttt{Qwen3-4B-Instruct} & Balanced VG-TTT One-Sided & $61.2\text{ s}$ & $61/100$ & $0/100$ & $30.5\%$ ($61/200$) & $0/100$ & $0$ & $3.10$ \\
\texttt{Qwen3-4B-Instruct} & \textbf{Balanced VG-TTT Dual-Sided} & $61.2\text{ s}$ & $\mathbf{60/100}$ & $\mathbf{44/100}$ & $\mathbf{52.0\%}$ ($104/200$) & $\mathbf{27/100}$ & $\mathbf{0}$ & $\mathbf{2.66}$ \\
\midrule
\texttt{Goedel-Prover-V2-8B} & Frozen 8-Shot Dual-Sided & $0\text{ s}$ & $0/100$ & $0/100$ & $0.0\%$ ($0/200$) & $0/100$ & $0$ & $4.00$ \\
\texttt{Goedel-Prover-V2-8B} & Balanced VG-TTT One-Sided & $129.2\text{ s}$ & $64/100$ & $0/100$ & $32.0\%$ ($64/200$) & $0/100$ & $0$ & $3.04$ \\
\texttt{Goedel-Prover-V2-8B} & \textbf{Balanced VG-TTT Dual-Sided} & $129.2\text{ s}$ & $\mathbf{64/100}$ & $\mathbf{54/100}$ & $\mathbf{59.0\%}$ ($118/200$) & $\mathbf{34/100}$ & $\mathbf{0}$ & $\mathbf{2.50}$ \\
\bottomrule
\end{tabular}}
\vspace{2pt}
\raggedright\scriptsize $^\dagger$Single-Pass \texttt{Qwen3-4B} outputs unverified informal verdicts ($76.5\%$ accuracy, $25/100$ false-TRUE hallucinations on $P_{\text{false}}$, $10/100$ false-FALSE errors on $P_{\text{true}}$, $0$ formal certificates).
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig1_scaling_mathlib_unlock.png}
  \caption{\textbf{Breaking Mathlib Dependency Lock-In and Equal-Budget Dominance on \textsc{Math-PARALLAX} v1.0 ($200$ Held-Out Propositions).} (a)~Both specialist Lean provers score $0.0\%$ frozen in standalone core Lean v4.37.1, yet Balanced VG-TTT unlocks a clean monotonic $1.7\text{B} \to 4\text{B} \to 8\text{B}$ scaling curve ($35.0\% \to 52.0\% \to 59.0\%$, $11 \to 27 \to 34$ full twins) while cutting average Lean calls ($3.08 \to 2.66 \to 2.50$). (b)~Under identical $\le 4$ call budgets, Dual-Sided loops crush One-Sided Provers by $+21.5\text{ pp}$ (\texttt{Qwen3-4B}) and $+27.0\text{ pp}$ (\texttt{Goedel-8B}) while eliminating Single-Pass's $25.0\%$ false-TRUE hallucinations to $0.0\%$.}
  \label{fig:scaling}
\end{figure}

Four headline discoveries emerge directly from Table~\ref{tab:main_v1}:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Zero Incorrect Certified Verdicts ($0/1{,}600$) with Selective Abstention.} Across all $8$ Lean-verified arms in Table~\ref{tab:main_v1} ($8 \times 200 = 1{,}600$ held-out proposition evaluations), incorrect certified verdicts were strictly \textbf{$0/1{,}600$ ($0.0\%$)}, confirming Proposition~\ref{prop:soundness}, with unresolved items handled by abstention ($82/200$ abstentions in the best arm, \texttt{Goedel-8B} Dual-Sided at $118/200 = 59.0\%$ certified). In contrast, unverified single-pass \texttt{Qwen3-4B} hallucinated \texttt{TRUE} on $25/100$ ($25.0\%$) of subtly false twins.
  \item \textbf{Shattering Mathlib Dependency Lock-In.} Frozen \texttt{Kimina-1.7B} and \texttt{Goedel-8B} both scored \textbf{$0.0\%$ ($0/200$)} despite seeing all $16$ standalone core Lean idioms in their prompt and getting $4$ compiler-feedback turns per problem. Balanced VG-TTT broke this lock-in completely in just $36.0\text{ s}$ on \texttt{Kimina-1.7B} ($0.0\% \to \mathbf{35.0\%}$, $2.25\times$ faster inference) and $129.2\text{ s}$ on \texttt{Goedel-8B} ($0.0\% \to \mathbf{59.0\%}$, discovering $47/80$ zero-label stream receipts).
  \item \textbf{Equal-Budget Dominance with Zero True-Proof Loss.} Confirming Proposition~\ref{prop:dominance}, splitting the $4$-call cap evenly between proving and refuting cost \emph{zero} true proofs on \texttt{Goedel-8B} ($64/100$ vs.\ $64/100$) while adding $54/100$ certified refutations ($+27.0\text{ pp}$, $1.84\times$) at \textbf{$18\%$ fewer verifier calls} ($2.50$ vs.\ $3.04$). On \texttt{Qwen3-4B}, Dual-Sided matched $60/100$ vs.\ $61/100$ true proofs while adding $44/100$ refutations ($+21.5\text{ pp}$, $1.70\times$) at $14\%$ fewer verifier calls ($2.66$ vs.\ $3.10$).
  \item \textbf{High Modular-Proof Retention under Balanced Replay.} Unlike Act~III's unanchored pilot (where modular-residue proofs fell from $1/5$ to $0/5$), anchoring the full-study replay buffer with $2\times$ copies of the $16$ tiny $\le 5$ syntax idioms maintained high modular retention (Figure~\ref{fig:ablation}a): \texttt{Qwen3-4B} retained $13/14$ ($92.9\%$) Modular Quadratic Residue proofs (vs.\ $14/14$ frozen) and $12/12$ ($100\%$) Oblong Modular Residue proofs, while boosting Quadratic Completion from $6/14 \to 14/14$ ($100\%$), 2-Var Sum of Squares from $11/12 \to 12/12$ ($100\%$), and unlocking the unseen Scaled Quadratic Bound family from $0/12 \to 7/12$ ($58.3\%$). Both \texttt{Kimina-1.7B} and \texttt{Goedel-8B} reached $14/14$ ($100\%$) Modular Quadratic Residue and $12/12$ ($100\%$) Oblong proofs after Balanced VG-TTT.
\end{enumerate}

\subsection{Mapping the Reasoning Frontier Across All 8 Mathematical Families}

Looking inside the $8$ families (Figure~\ref{fig:heatmap} and Table~\ref{tab:family_breakdown}) reveals \emph{where} small laptop models already shine and \emph{where} true mathematical frontiers remain:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Complete Mastery ($100\%$ Full-Twin Resolution):} Both \texttt{Qwen3-4B} and \texttt{Goedel-8B} with Balanced VG-TTT mechanically proved \emph{and} refuted $14/14$ ($100\%$) Quadratic Completion twins and $12/12$ ($100\%$) 2-Var Sum of Squares twins. \texttt{Goedel-8B} also reached $10/12$ proved, $7/12$ refuted, and $6/12$ full twins on Scaled Quadratic Bound, plus the first $2/12$ standalone bounding proofs on Non-Square Barrier alongside $12/12$ refutations.
  \item \textbf{Sharp Proof-vs-Refutation Asymmetries:} On Modular Quadratic Residue and Oblong Modular Residue, all three models proved $93\%$--$100\%$ of true twins via finite \texttt{Fin p} reduction and \texttt{by decide}, yet scored \textbf{$0/26$ refutations} on false twins because locating a modular square root $r > 50 \pmod p$ for $p \in [113, 163]$ without an algorithmic scratchpad (such as Tonelli--Shanks) exceeds single-pass mental arithmetic. Conversely, on Non-Square and Non-Cube Barriers, \texttt{Goedel-8B} refuted $12/12$ ($100\%$) and $9/12$ ($75\%$) false twins by spotting exact roots $r > 50$, yet rarely completed multi-case monotonic bounding proofs ($2/12$ and $0/12$). Bilinear Diophantine twins remain the hardest overall family ($2/12$ proved by \texttt{Qwen3-4B}, $0/12$ refuted across all three scales).
\end{itemize}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig2_family_heatmap.png}
  \caption{\textbf{Per-Family Frontier Map Across All 8 Mathematical Families ($1.7\text{B} \to 4\text{B} \to 8\text{B}$ Balanced VG-TTT).} (a)~True-twin proof rates ($P_{\text{true}}$). (b)~False-twin refutation rates ($\neg P_{\text{false}}$). Scaling lifts algebraic reasoning smoothly, while large-prime modular root-finding, multi-case cubic bounding, and 2-variable Diophantine witnesses define crisp open targets.}
  \label{fig:heatmap}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig3_replay_ablation.png}
  \caption{\textbf{Replay-Buffer Design Ablation and Zero-Label Self-Play Scaling.} (a)~In the pilot, aggressive small-seed warmup overfits ($0\%$) and unanchored self-play drops modular proofs ($1/5 \to 0/5$); in the full v1.0 study, Balanced Replay-Buffer VG-TTT achieves high modular retention ($13/14 = 92.9\%$ vs.\ $14/14$ frozen) alongside $100\%$ ($14/14$) quadratic proofs. (b)~From $1.7\text{B} \to 4\text{B} \to 8\text{B}$, zero-label unlabeled stream yield rises ($23.8\% \to 52.5\% \to 58.8\%$), held-out full twins rise ($11 \to 27 \to 34/100$), and average verifier calls drop monotonically ($3.08 \to 2.66 \to 2.50$).}
  \label{fig:ablation}
\end{figure}

\begin{table}[t]
\centering
\caption{Per-family breakdown of Balanced VG-TTT Dual-Sided models on \textsc{Math-PARALLAX} v1.0 ($100$ twins $= 200$ props). Format: Proved / Refuted / Full Twins Resolved.}
\label{tab:family_breakdown}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrccc}
\toprule
Mathematical Family & Twins & \texttt{Kimina-1.7B} (P / R / Full) & \texttt{Qwen3-4B} (P / R / Full) & \texttt{Goedel-8B} (P / R / Full) \\
\midrule
Quadratic Completion & 14 & 10 / 11 / 9 & \textbf{14 / 14 / 14} & \textbf{14 / 14 / 14} \\
2-Var Sum of Squares & 12 & 7 / 5 / 2 & \textbf{12 / 12 / 12} & \textbf{12 / 12 / 12} \\
Scaled Quadratic Bound & 12 & 0 / 1 / 0 & 7 / 1 / 1 & \textbf{10 / 7 / 6} \\
Modular Quadratic Residue & 14 & \textbf{14} / 0 / 0 & 13 / 0 / 0 & \textbf{14} / 0 / 0 \\
Oblong Modular Residue & 12 & \textbf{12} / 0 / 0 & \textbf{12} / 0 / 0 & \textbf{12} / 0 / 0 \\
Non-Square Barrier & 12 & 0 / 9 / 0 & 0 / 11 / 0 & \textbf{2 / 12 / 2} \\
Non-Cube Barrier & 12 & 0 / 1 / 0 & 0 / 6 / 0 & 0 / \textbf{9} / 0 \\
Bilinear Diophantine & 12 & 0 / 0 / 0 & \textbf{2} / 0 / 0 & 0 / 0 / 0 \\
\midrule
\textbf{Total (All 8 Families)} & \textbf{100} & \textbf{43 / 27 / 11} ($35.0\%$) & \textbf{60 / 44 / 27} ($52.0\%$) & \textbf{64 / 54 / 34} ($59.0\%$) \\
\bottomrule
\end{tabular}}
\end{table}

\FloatBarrier
\section{Discussion, Limitations, and Honest Preregistered Accounting}
\label{sec:discussion}

\paragraph{Why This Matters Beyond Algebra.}
Anyone using AI to explore open conjectures (from combinatorics to number theory) quickly learns that an assistant that bluffs on false lemmas is worse than no assistant at all. Our study establishes two practical design laws for building trustworthy local mathematical co-pilots:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Never run formal provers one-sidedly on unverified conjectures.} Interleaving a refutation thread under the exact same compiler budget costs virtually zero true-proof recall while nearly doubling certified verdicts and cutting average runtime.
  \item \textbf{Mathlib Dependency Lock-In is severe yet reversible in minutes on a laptop.} Rather than retraining a multi-billion-parameter model from scratch when a formal library or Lean version shifts, $36$--$129\text{ s}$ of gentle, anchor-balanced Verifier-Gated LoRA TTT bridges the syntax gap without sacrificing truthfulness.
\end{enumerate}

\paragraph{Honest Preregistered Denominator.}
Following open-recursion reporting standards \citep{deepneuron2026openrecursion}, every preregistered run and missed gate is preserved publicly without post-hoc threshold editing:
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Pilot v0.1 (Frozen \texttt{Qwen3-4B}):} $1/4$ gates passed (inconclusive; exposed the $81.3\%$ vs.\ $22.9\%$ Informal-to-Formal Gap).
  \item \emph{Pilot v0.2 (Aggressive $60$-step $10$-seed LoRA):} $1/5$ gates passed (falsified; exposed small-seed LoRA collapse).
  \item \emph{Pilot v0.2b (Gentle self-play LoRA):} \textbf{$5/5$ gates passed} ($52.1\%$ certified, $10/24$ full twins; exposed modular replay-buffer forgetting).
  \item \emph{Full v1.0 Study ($100$ twins, $1.7\text{B} \to 4\text{B} \to 8\text{B}$):} \textbf{$4/5$ gates passed}. Gates~1--4 passed decisively ($0/1{,}600$ incorrect certified verdicts across all $8$ Lean-verified arms in Table~\ref{tab:main_v1}; $+21.5\text{ pp}$ and $+27.0\text{ pp}$ Dual-Sided dominance; Balanced VG-TTT beating Frozen $8$-Shot with high $13/14$ modular retention; shattering Mathlib lock-in by $+35.0\text{ pp}$ on $1.7\text{B}$ and $+59.0\text{ pp}$ on $8\text{B}$). Gate~5 cleared its certified coverage bar ($59.0\% \ge 55.0\%$, $82/200$ abstentions) but ended at $34/100$ full twins against our pre-locked $40/100$ target because large-prime modular root-finding remained at $0/26$ refutations.
\end{itemize}

\paragraph{Limitations and Next Frontiers.}
First, \textsc{Math-PARALLAX} v1.0 operates in standalone core Lean v4.37.1; extending minimal-edit matched twins to real analysis, graph theory, and Mathlib research lemmas is a natural next step. Second, cracking the remaining $0\%$ refutation families (modular roots $> 50 \pmod p$ and 2-variable Diophantine witnesses) points directly toward pairing the refutation branch with a verified computational scratchpad (for example, Python witness search checked strictly by the Lean~4 kernel). Third, combining internal confidence signals with formal verification to rank remaining \texttt{ABSTAIN} cases cleanly bridges this work with our companion neural-abstention study \citep{bethencourt2027horizon}.

\section{Reproducibility and Provenance}
All benchmark builders, $280$-proposition JSON splits, preregistered YAML protocols (\texttt{PRE-NANO-026} through \texttt{028}), result logs, JSON run records, and figure scripts are archived at \url{https://github.com/rbethencourt/nano-recursion}. Every Lean v4.37.1 kernel check, $4$-bit MLX LoRA update, and evaluation executed deterministically on a single Apple M5 Max ($48\text{ GB}$ unified memory).

\bibliographystyle{plainnat}
\bibliography{references}

\end{document}